\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs,xcolor}
\usepackage{tikz}
\definecolor{ink}{HTML}{133B52}
\definecolor{sea}{HTML}{00796F}
\definecolor{brick}{HTML}{AA4927}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Choosing a step in continuous q for random-cluster reweighting},pdfauthor={Yan Ru Pei},pdfkeywords={random clusters, percolation, Monte Carlo}}

\newcommand{\E}{\mathbb E}

\newcommand{\paperhead}[1]{%
\noindent{\small\textsf{\color{sea}\textbf{COMPUTATIONAL PHYSICS}\hfill 17 DECEMBER 2026}}\par
\vspace{4pt}\hrule height 0.6pt\vspace{13pt}
{\raggedright\color{ink}\Large\bfseries #1\par}
\vspace{7pt}\noindent Yan Ru Pei\quad {\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}\par\vspace{7pt}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\begin{document}
\paperhead{Choosing a step in continuous $q$ for random-cluster reweighting}

\begin{abstract}
A run at one cluster weight can estimate observables at a nearby weight.
We test how to choose the separation on the square-lattice self-dual
curve. Across 160 Chayes--Machta source runs at five real cluster weights
and four sizes, a short independent pilot gave a median absolute deviation
of 0.0218 from the target weight fraction of one half. A shortcut based on
size alone gave 0.0337. The shortcut sometimes did better, particularly on
small grids. We report the individual settings, compare with direct
simulation and distinguish weight overlap from precision in a correlated
sample.
\end{abstract}

\section{Changing the cluster weight}
What does it mean to simulate two and a half colors? On a periodic $L$ by
$L$ square grid, keep a set of open bonds. Let $M$ count open bonds and
$K$ count connected components, including isolated sites. The graph has
weight $q^K v^M$ with $v=p/(1-p)$. At integer $q$, the factor $q^K$
counts assignments of one color per component. The weight still makes
sense at $q=2.5$, and we can sample the graph directly.

Along $v=\sqrt q$ put $X=K+M/2$. Changing $q$ to $q'=qe^\delta$
multiplies the unnormalized weight by $e^{\delta X}$. Thus a single
series $X_i$ determines the relative influence of all $n$ source graphs,
\[
 w_i=\frac{e^{\delta X_i}}{\sum_j e^{\delta X_j}},\qquad
 F=\frac{1}{n\sum_i w_i^2}.
\]
The fraction $F$ is one for equal weights and approaches $1/n$ when a
single graph dominates. Random-cluster histogram reweighting has a long
history \cite{WH}. The combination $X$ occurs in critical Potts
fluctuations \cite{Hu}. Our question is how well a local variance rule
calibrates $F$ on held-out samples.

For a Gaussian source variable of variance $s^2$, its population fraction
$(\E e^{\delta X})^2/\E e^{2\delta X}$ equals $\exp(-s^2\delta^2)$ by the
normal moment formula. Substitution of a pilot standard deviation
$\widehat s$ gives $|\delta|=\sqrt{\log 2}/\widehat s$ for a target of
one half. This parallels local adaptation in ensemble annealing \cite{Ha}.
We test the approximation empirically, including at noninteger $q$.

\paragraph{Direct sampling at real $q$.}
For $q\ge1$, split each component's weight as $q=1+(q-1)$. In the
expanded product, call components taking the first term active. Given
the graph, each component is active independently with probability
$1/q$. Given the active vertex set and the inactive bonds, edges across
the two sets must be closed. Inside the active set the cluster factors
are all one, leaving independent bonds with odds $v$. Alternating these
two conditional draws preserves the graph law and needs no color count.
\newpage

\section{Three rules for the same source run}
We used single-active-color Chayes--Machta \cite{GO} starting from empty
bonds. Each sweep marks components independently with probability $1/q$
and redraws edges between marked sites independently with probability
$p=\sqrt q/(1+\sqrt q)$. At $q=1$ this refreshes the entire graph. Each
run discarded 4,096 sweeps. A separate pilot kept 4,096 graphs and the
source and direct runs each kept 16,384, one per sweep. We used distinct
seeds throughout. Each of the 20 settings has eight replicas.

We compared fixed magnitude $0.2$, a shortcut $3.8/L$ chosen after earlier
exploration near $q=2$, and the pilot rule. The sign was positive for
$q=1,2$ and negative for $q=2.5,3,4$. The rules generally target different
$q'$. The comparison measures calibration to $F=1/2$. It does not compare
accuracy at a common destination or charge for the extra pilot.

\begin{table}[h!]\centering
\caption{Medians across eight runs. The three $F$ columns give weight
fractions. The two $D$ columns give medians of $|F-1/2|$ for shortcut
and pilot. The last columns give mean paired differences $\pm$ one
standard error for winding and density at the pilot target.}\label{tab}
\smallskip
\setlength{\tabcolsep}{3.7pt}\footnotesize
\begin{tabular}{@{}rrrrrrrrr@{}}
\toprule
$q$ & $L$ & $F_{\rm fixed}$ & $F_{\rm short}$ & $F_{\rm pilot}$ &
$D_{\rm short}$ & $D_{\rm pilot}$ & $\Delta_{\rm wind}$ & $\Delta_{\rm density}$\\
\midrule
1 & 8 & 0.8938 & 0.5047 & 0.4477 & 0.0055 & 0.0523 & $0.00007\pm 0.00329$ & $0.00024\pm 0.00035$ \\
1 & 16 & 0.6460 & 0.5366 & 0.4629 & 0.0366 & 0.0371 & $-0.00137\pm 0.00330$ & $0.00011\pm 0.00007$ \\
1 & 32 & 0.1806 & 0.5498 & 0.4763 & 0.0498 & 0.0237 & $0.00354\pm 0.00204$ & $0.00002\pm 0.00007$ \\
1 & 64 & 0.0062 & 0.5614 & 0.4917 & 0.0614 & 0.0111 & $-0.00008\pm 0.00246$ & $0.00000\pm 0.00003$ \\
\addlinespace[3pt]
2 & 8 & 0.8688 & 0.4379 & 0.4523 & 0.0621 & 0.0477 & $-0.00339\pm 0.00425$ & $-0.00070\pm 0.00114$ \\
2 & 16 & 0.5790 & 0.4582 & 0.4714 & 0.0418 & 0.0286 & $0.00100\pm 0.00855$ & $0.00014\pm 0.00102$ \\
2 & 32 & 0.1251 & 0.4766 & 0.4999 & 0.0234 & 0.0066 & $0.00261\pm 0.00916$ & $-0.00003\pm 0.00041$ \\
2 & 64 & 0.0057 & 0.4947 & 0.5101 & 0.0053 & 0.0107 & $-0.00520\pm 0.00760$ & $0.00001\pm 0.00021$ \\
\addlinespace[3pt]
2.5 & 8 & 0.8773 & 0.5071 & 0.5535 & 0.0071 & 0.0535 & $-0.00490\pm 0.00539$ & $0.00058\pm 0.00063$ \\
2.5 & 16 & 0.5991 & 0.4900 & 0.5179 & 0.0100 & 0.0179 & $0.00288\pm 0.00543$ & $0.00036\pm 0.00043$ \\
2.5 & 32 & 0.1563 & 0.4884 & 0.5198 & 0.0116 & 0.0206 & $-0.00510\pm 0.00789$ & $-0.00040\pm 0.00045$ \\
2.5 & 64 & 0.0064 & 0.4767 & 0.5073 & 0.0233 & 0.0115 & $0.01077\pm 0.00745$ & $0.00041\pm 0.00027$ \\
\addlinespace[3pt]
3 & 8 & 0.8704 & 0.4919 & 0.5511 & 0.0098 & 0.0511 & $0.00347\pm 0.00754$ & $0.00001\pm 0.00096$ \\
3 & 16 & 0.5858 & 0.4760 & 0.5218 & 0.0240 & 0.0277 & $-0.00127\pm 0.00742$ & $-0.00069\pm 0.00076$ \\
3 & 32 & 0.1153 & 0.4458 & 0.5032 & 0.0542 & 0.0182 & $-0.01240\pm 0.01658$ & $-0.00088\pm 0.00087$ \\
3 & 64 & 0.0042 & 0.4688 & 0.5138 & 0.0312 & 0.0138 & $0.00576\pm 0.01170$ & $0.00006\pm 0.00058$ \\
\addlinespace[3pt]
4 & 8 & 0.8575 & 0.4493 & 0.5313 & 0.0507 & 0.0313 & $-0.00023\pm 0.00864$ & $0.00104\pm 0.00189$ \\
4 & 16 & 0.5615 & 0.4450 & 0.5114 & 0.0550 & 0.0286 & $0.00256\pm 0.01223$ & $-0.00046\pm 0.00122$ \\
4 & 32 & 0.0883 & 0.4128 & 0.4880 & 0.0872 & 0.0204 & $-0.00313\pm 0.01500$ & $-0.00012\pm 0.00120$ \\
4 & 64 & 0.0030 & 0.4043 & 0.4857 & 0.0957 & 0.0184 & $-0.03674\pm 0.02386$ & $-0.00245\pm 0.00146$ \\
\bottomrule
\end{tabular}
\end{table}

\noindent Pooling all runs equally, the median absolute misses were
0.3722, 0.0337 and 0.0218 respectively. The pilot came closer than the
fixed rule in 158 of 160 pairs and closer than the shortcut in 101.
Comparing median absolute misses within each setting, the pilot beat the
shortcut in 12 of 20. At $q=2.5$, the shortcut won on the three smaller
grids. A median of absolute misses can exceed the distance of the median
fraction from one half, as at $q=2$, $L=32$.

\paragraph{Implementation checks.}
For every pilot target we checked the normalized weights against the
two-count formula using $K$ and $M$ separately. A small-graph test also
reweights all 16 subsets of an open-boundary four-cycle from fair bonds
and compares both mean counts with exact enumeration. These checks
address the weight computation. They cannot detect incomplete sampling.

\newpage
\section{What survives a direct check?}
\begin{figure}[h!]\centering
\begin{tikzpicture}[x=2.35cm,y=16cm,font=\small]
\foreach \y in {.40,.45,.50,.55}{
 \draw[ink!15] (-.24,\y)--(4.24,\y);
 \node[left] at (-.24,\y) {$\y$};}
\draw[ink,dashed] (-.24,.50)--(4.24,.50);
\node[below] at (0,.37) {$1$};
\draw[ink!35,line width=1pt] (0,0.5614) -- (0,0.4917);
\fill[sea] (0,0.4917) circle (2.6pt);
\draw[brick,thick] (0,0.5614) ++(-2pt,-2pt) rectangle ++(4pt,4pt);
\node[below] at (1,.37) {$2$};
\draw[ink!35,line width=1pt] (1,0.4947) -- (1,0.5101);
\fill[sea] (1,0.5101) circle (2.6pt);
\draw[brick,thick] (1,0.4947) ++(-2pt,-2pt) rectangle ++(4pt,4pt);
\node[below] at (2,.37) {$2.5$};
\draw[ink!35,line width=1pt] (2,0.4767) -- (2,0.5073);
\fill[sea] (2,0.5073) circle (2.6pt);
\draw[brick,thick] (2,0.4767) ++(-2pt,-2pt) rectangle ++(4pt,4pt);
\node[below] at (3,.37) {$3$};
\draw[ink!35,line width=1pt] (3,0.4688) -- (3,0.5138);
\fill[sea] (3,0.5138) circle (2.6pt);
\draw[brick,thick] (3,0.4688) ++(-2pt,-2pt) rectangle ++(4pt,4pt);
\node[below] at (4,.37) {$4$};
\draw[ink!35,line width=1pt] (4,0.4043) -- (4,0.4857);
\fill[sea] (4,0.4857) circle (2.6pt);
\draw[brick,thick] (4,0.4043) ++(-2pt,-2pt) rectangle ++(4pt,4pt);
\node[anchor=west,sea] at (-.24,.595) {\textbf{Filled circle}\quad Pilot};
\node[anchor=west,brick] at (1.75,.595) {\textbf{Open square}\quad Shortcut};
\end{tikzpicture}
\caption{Median weight fraction by source $q$ at $L=64$. The dashed line
marks the target. The median fixed-step fraction is below 0.007
at each source $q$ and lies outside this scale.}\label{fig}
\end{figure}
The pilot destinations ranged from $q'=1.066$ to $3.796$ after rounding.
For each, we estimated the probability of nonzero winding along the row
axis and the mean density $M/(2L^2)$. We subtracted the direct mean at
that same destination from the weighted mean $\sum_i w_i A_i$ of each
observable $A$. The errors in Table~\ref{tab} divide the sample standard
deviation of eight differences by $\sqrt8$. They include variation across
pilot targets. The largest absolute mean discrepancies occurred at
$q=4$, $L=64$, with $-0.03674$ for winding and $-0.00245$ for density.

The median absolute difference in winding frequency between the second
and first halves of the source runs was 0.0166 and the maximum was 0.2356.
For the direct runs these values were 0.0181 and 0.2059. Restricting
to $q=4$, $L=64$, the median absolute shifts rose to 0.148 and 0.123
for source and direct runs, respectively. This variation limits a comparison
with direct simulation. Neither chain is a certified
equilibrium reference. A useful weight fraction can still come from a
slowly changing series. The companion study \emph{Bond and cluster
fluctuations in critical random-cluster simulations} examines this issue
on the same source graphs.

\paragraph{Reproduction.}
The \href{https://github.com/PeaBrane/peapods/tree/caf12c225750b796076741cb35a94e3da89a94ee/validation/fk_critical}{Peapods study directory} at commit\newline
\texttt{caf12c225750b796076741cb35a94e3da89a94ee}
includes the seeds, code, run summaries, checksums and a table guide.
The script \texttt{summary.py} reproduces the tables from \texttt{runs.csv}
using only standard Python. A fresh build reproduced the run file byte for
byte on the reference platform.

\paragraph{AI assistance.} OpenAI Codex contributed to the study design,
code, analysis and writing.

\end{document}